\documentclass[11pt]{amsart}
\newcommand{\paperauthor}{Kish.}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={No polyomino can be added to the X and N pentominoes to give the same shape},pdfauthor={Kish.}}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newtheorem*{maintheorem}{Main Theorem}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\G}{\mathcal{G}}
\newcommand{\Dm}{\mathcal{D}}
\newcommand{\pageurl}{\url{https://erich-friedman.github.io/mathmagic/1106.html}}
\newcommand{\codeurl}{\url{https://github.com/kishworlds/xn-pentomino}}

\definecolor{xcol}{RGB}{61,124,216}
\definecolor{ncol}{RGB}{238,138,40}
\definecolor{scol}{RGB}{48,168,100}

\title[Adding a polyomino to the X and N pentominoes]{No polyomino can be added to the X and N pentominoes to give the same shape}
\author{\paperauthor}
\date{December 4, 2026}

\begin{document}

\begin{abstract}
Erich Friedman's Problem of the Month for November 2006 asks, for two polyominoes $P_1$ and $P_2$ of
the same area, for the smallest polyomino $S$ such that one copy of $P_1$ and $S$ can tile the same
shape as one copy of $P_2$ and $S$. His table for the pairs of pentominoes, reflections allowed, has
exactly one entry marked ``?'': the X and N pentominoes. We prove that this pair has no solution: there is
no finite edge-connected set of cells $S$, of any size, such that a copy of X and a copy of $S$ tile
the same set of cells as a copy of N and a copy of $S$. The proof decomposes the common shape into
chains of the lattice isometry that relates the two copies of $S$, bounds the isometry and the lengths
of the chains, and reduces the question to a finite computation. The theorem is formally verified in
Lean~4 with Mathlib; the finite part is evaluated by the Lean kernel, and the proof uses only the
standard axioms. By computer we also find that, if $S$ may be disconnected, there is exactly one
solution up to congruence, the three-cell $S$ shown on Friedman's page by Corey Plover, and that this
$S$ is not even king-connected. Separately, and by computer only (not in Lean), we settle the seven
entries marked ``?'' in the table for pentominoes that may not be turned over: none of them has a
solution.
\end{abstract}

\maketitle

\section{Introduction}

In the Problem of the Month for November 2006 on his Math Magic pages \cite{F}, Erich Friedman asks:
\begin{quote}
``Given two polyominoes P$_1$ and P$_2$ with the same area, what is the smallest area of a polyomino S so
that one copy of P$_1$ and S can tile the same shape as one copy of P$_2$ and S?''
\end{quote}
The page answers this for tetrominoes and for pentominoes, and says of the pentominoes: ``There are
several cases that require area 5 or more, one really huge solution, and one unsolved case.'' The
unsolved case is the entry marked by a red ``?'' in the row of the N pentomino and the column of the
X pentomino of the table ``Pentomino Solutions'' (in the page's source the row and column images are
\texttt{S5.gif} and \texttt{X5.gif}; \texttt{S5.gif} shows the pentomino usually called N, see
Figure~\ref{fig:XN}). The statement of the problem asks: ``Can you find a polyomino S that works for
the unknown case?'' We show that no such $S$ exists.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.55]
\fill[xcol] (-0.50,-0.50) rectangle ++(1,1);
\fill[xcol] (0.50,-0.50) rectangle ++(1,1);
\fill[xcol] (-1.50,-0.50) rectangle ++(1,1);
\fill[xcol] (-0.50,0.50) rectangle ++(1,1);
\fill[xcol] (-0.50,-1.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (-0.50,-0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (0.50,-0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (-1.50,-0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (-0.50,0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (-0.50,-1.50) rectangle ++(1,1);
\draw[line width=1.4pt] (1.50,-0.50)--(1.50,0.50);
\draw[line width=1.4pt] (0.50,0.50)--(1.50,0.50);
\draw[line width=1.4pt] (0.50,-0.50)--(1.50,-0.50);
\draw[line width=1.4pt] (-1.50,-0.50)--(-1.50,0.50);
\draw[line width=1.4pt] (-1.50,0.50)--(-0.50,0.50);
\draw[line width=1.4pt] (-1.50,-0.50)--(-0.50,-0.50);
\draw[line width=1.4pt] (0.50,0.50)--(0.50,1.50);
\draw[line width=1.4pt] (-0.50,0.50)--(-0.50,1.50);
\draw[line width=1.4pt] (-0.50,1.50)--(0.50,1.50);
\draw[line width=1.4pt] (0.50,-1.50)--(0.50,-0.50);
\draw[line width=1.4pt] (-0.50,-1.50)--(-0.50,-0.50);
\draw[line width=1.4pt] (-0.50,-1.50)--(0.50,-1.50);
\fill (0.00,0.00) circle (1.3pt);
\fill (1.00,0.00) circle (1.3pt);
\fill (-1.00,0.00) circle (1.3pt);
\fill (0.00,1.00) circle (1.3pt);
\fill (0.00,-1.00) circle (1.3pt);
\node at (0,-2.1) {$X$};
\draw[line width=0.5pt] (0,0)--(-1.45,1.45) node[anchor=south east,inner sep=1pt,font=\scriptsize] {$(0,0)$};
\fill[ncol] (4.00,-2.00) rectangle ++(1,1);
\fill[ncol] (4.00,-1.00) rectangle ++(1,1);
\fill[ncol] (4.00,0.00) rectangle ++(1,1);
\fill[ncol] (5.00,0.00) rectangle ++(1,1);
\fill[ncol] (5.00,1.00) rectangle ++(1,1);
\draw[white,line width=0.6pt] (4.00,-2.00) rectangle ++(1,1);
\draw[white,line width=0.6pt] (4.00,-1.00) rectangle ++(1,1);
\draw[white,line width=0.6pt] (4.00,0.00) rectangle ++(1,1);
\draw[white,line width=0.6pt] (5.00,0.00) rectangle ++(1,1);
\draw[white,line width=0.6pt] (5.00,1.00) rectangle ++(1,1);
\draw[line width=1.4pt] (5.00,-2.00)--(5.00,-1.00);
\draw[line width=1.4pt] (4.00,-2.00)--(4.00,-1.00);
\draw[line width=1.4pt] (4.00,-2.00)--(5.00,-2.00);
\draw[line width=1.4pt] (5.00,-1.00)--(5.00,0.00);
\draw[line width=1.4pt] (4.00,-1.00)--(4.00,0.00);
\draw[line width=1.4pt] (4.00,0.00)--(4.00,1.00);
\draw[line width=1.4pt] (4.00,1.00)--(5.00,1.00);
\draw[line width=1.4pt] (6.00,0.00)--(6.00,1.00);
\draw[line width=1.4pt] (5.00,0.00)--(6.00,0.00);
\draw[line width=1.4pt] (6.00,1.00)--(6.00,2.00);
\draw[line width=1.4pt] (5.00,1.00)--(5.00,2.00);
\draw[line width=1.4pt] (5.00,2.00)--(6.00,2.00);
\fill (4.50,-1.50) circle (1.3pt);
\fill (4.50,-0.50) circle (1.3pt);
\fill (4.50,0.50) circle (1.3pt);
\fill (5.50,0.50) circle (1.3pt);
\fill (5.50,1.50) circle (1.3pt);
\node at (5.0,-2.6) {$N$};
\draw[line width=0.5pt] (4.50,-1.50)--(3.20,-1.50) node[anchor=east,inner sep=1pt,font=\scriptsize] {$(0,0)$};
\end{tikzpicture}
\caption{The pentominoes $X$ and $N$ as sets of cells (cell centres marked). The labels are the usual
letter names; on Friedman's page $N$ is the image \texttt{S5.gif}.}
\label{fig:XN}
\end{figure}

Cells are the points of $\Z^2$ (the centres of the unit squares). A \emph{copy} of a set of cells is
its image under a \emph{lattice isometry} $p\mapsto Ap+b$, where $A$ is one of the eight matrices
$\left(\begin{smallmatrix}\pm1&0\\0&\pm1\end{smallmatrix}\right)$,
$\left(\begin{smallmatrix}0&\pm1\\\pm1&0\end{smallmatrix}\right)$ (rotations and reflections) and
$b\in\Z^2$. We put
\begin{align*}
X&=\{(0,0),(1,0),(-1,0),(0,1),(0,-1)\},\\
N&=\{(0,0),(0,1),(0,2),(1,2),(1,3)\}.
\end{align*}
A set of cells $S$ is \emph{edge-connected} if it is nonempty and any two of its cells are joined by
a sequence of cells of $S$ in which consecutive cells differ by a unit vector. Section~\ref{sec:setting}
gives the precise reading of the problem.

\begin{maintheorem}
There is no finite edge-connected set of cells $S\subset\Z^2$ with lattice isometries
$h_1,h_2,h_3,h_4$ such that
\[
h_1(X)\cap h_2(S)=\emptyset,\quad h_3(N)\cap h_4(S)=\emptyset,\quad
h_1(X)\cup h_2(S)=h_3(N)\cup h_4(S).
\]
\end{maintheorem}

There is no condition on the common shape $T=h_1(X)\cup h_2(S)$: it need not be connected or simply
connected, and the size of $S$ is not bounded. Reflections are allowed in all four isometries.

\begin{corollary}\label{cor:table}
The entry for N and X in Friedman's table of pentomino pairs (reflections allowed) has no solution: no
polyomino $S$ of any area works. This was the only entry of that table marked ``?''.
\end{corollary}

The Main Theorem is formally verified in Lean~4 (Section~\ref{sec:lean}). Two further results are
proved by computer only.

\begin{proposition}[computer-verified]\label{prop:disc}
Up to congruence there is exactly one finite set of cells $S$, connected or not, for which the
three conditions of the Main Theorem hold: the three-cell set of Figure~\ref{fig:plover}, which
consists of one cell and a domino. The common shape $T$ has eight cells. This $S$ is not
king-connected (no two of its parts share even a corner).
\end{proposition}

This is the solution that Corey Plover gave on Friedman's page: ``Corey Plover noticed that there are
smaller solutions if we allow king-connected polyominoes or disconnected polyominoes'', followed by two
pictures credited to him, one of which (\texttt{S5+X5}) shows this configuration. Proposition~\ref{prop:disc}
says that for X and N his solution is the only one of any kind, and that allowing king-connected $S$
does not help.

Friedman's page also has a table ``Non-Flip Pentomino Solutions'', for pentominoes that may not be
turned over. It is introduced with the sentence ``Corey Plover is not a big fan of flipping polyominoes
over, so he was interested in the solutions with this restriction.'' That table has seven entries
marked ``?''.

\begin{proposition}[computer-verified, not formalized]\label{prop:noflip}
If copies are taken under rotations and translations only, none of the seven pairs marked ``?'' in the
non-flip table, namely I and F, I and F$'$, L and X, L$'$ and X, N and X, N$'$ and X, and W and T
(primes denote mirror images), has an edge-connected $S$.
\end{proposition}

The pairs N--X and N$'$--X also follow from the Main Theorem, since a solution with rotations only is
in particular a solution with reflections allowed (Remark~\ref{rem:NX}). The other five rest on the
computation of Section~\ref{sec:noflip}.

\subsection*{What is not claimed} We do not determine the smallest $S$ for any pair beyond what the page
already lists; in particular we have not reproduced the value $23$ in either table. We have not
checked whether the X--N case was settled elsewhere after the last change to Friedman's page. The
saved copy of the page that we used (retrieved on December 4, 2026) ends with ``Last updated
4/19/09.'' but contains a passage beginning ``In 2012, George Sicherman studied the problem for triples of
pentominoes''; in that copy the entry is still ``?''. Pairs of hexominoes and other polyforms are not
treated (Section~\ref{sec:open}).

\subsection*{Credits} The problem and both tables are from Friedman's page \cite{F}. The page credits
Corey Plover with the picture of the area-$23$ solution for U and X below the first table, with the
interest in the non-flip version quoted above, and with the king-connected and disconnected solutions,
among them the configuration of Figure~\ref{fig:plover}. The page credits George Sicherman with later
additions, among them the study of triples of pentominoes (``In 2012, George Sicherman studied the
problem for triples of pentominoes''), several of the large hexomino solutions, the three pictures
under ``Here are the largest known solutions:'' after the non-flip table, and the results for
pentahexes, polyiamonds, polyaboloes, polylines, pentacubes and pentapents.

\subsection*{Outline} Section~\ref{sec:setting} fixes the setting and reduces the problem to a normal
form with one isometry $g$. Section~\ref{sec:plover} describes the disconnected solution.
Section~\ref{sec:lemmas} proves four lemmas: the shape is a union of $g$-chains and finite $g$-orbits
(Lemma~\ref{lem:chains}), $g$ and the chain lengths are bounded (Lemma~\ref{lem:bounds}), two cells of
$X$ on one orbit bound the chains (Lemma~\ref{lem:orbit}), and isometries of infinite order have no
finite orbits (Lemma~\ref{lem:nocycle}). Section~\ref{sec:cert} describes the finite computation that
completes the proof and gives its exact counts. Section~\ref{sec:checks} lists independent checks.
Section~\ref{sec:lean} describes the Lean formalization, Section~\ref{sec:noflip} the non-flip table,
and Section~\ref{sec:open} what remains open.

\subsection*{How this proof was found} The argument, the programs, the Lean code and most of the text
were produced by the AI system Claude (Anthropic), working under the author's direction, together with
computer search. The proofs and the computations were checked by a separate AI review pass, which also
wrote its own search programs (Section~\ref{sec:checks}); its remarks on an earlier version are
incorporated. No human mathematician has reviewed this paper.

\subsection*{Programs and Lean code} The programs, their outputs and the Lean code are public at \codeurl.
File names refer to that repository: programs and logs are in \texttt{code/}, the reviewer's in
\texttt{review/v1/}, the Lean project in \texttt{lean/}; \texttt{numbers.md} gives the source of every number.

\section{Setting}\label{sec:setting}

\subsection{Lattice isometries}
Let $\Dm$ be the group of the eight matrices listed in the introduction (the signed permutation
matrices) and $\G=\{p\mapsto Ap+b:\ A\in\Dm,\ b\in\Z^2\}$. Elements of $\G$ with $\det A=1$ are
\emph{direct}. Every element of $\G$ maps cells to cells and preserves edge-adjacency, so it maps
edge-connected sets to edge-connected sets.

\begin{remark}\label{rem:iso}
These are all the motions that matter. Let $\varphi$ be an isometry of the plane that maps the union of
the closed unit squares of a polyomino onto a union of closed unit squares of the grid. The boundary of
the image consists of axis-parallel segments, so the linear part of $\varphi$ maps the coordinate
directions to coordinate directions and lies in $\Dm$; a square is mapped to a square of the grid, so
its centre goes to a point of $\Z^2$, and $\varphi$ restricted to the centres is in $\G$. Rotations about
half-integer points, reflections in half-integer or diagonal lines and all glide reflections of the grid
are of this form.
\end{remark}

\subsection{The problem}
Let $P_1,P_2$ be finite sets of cells with $|P_1|=|P_2|$. A finite set $S$ \emph{works} for
$(P_1,P_2)$ if there are $h_1,\dots,h_4\in\G$ with
\begin{equation}\label{eq:tiling}
h_1(P_1)\cap h_2(S)=\emptyset,\quad h_3(P_2)\cap h_4(S)=\emptyset,\quad h_1(P_1)\cup h_2(S)=h_3(P_2)\cup h_4(S).
\end{equation}
In the \emph{non-flip} version all $h_i$ must be direct. Friedman's problem asks for the least $|S|$
over edge-connected $S$ (``a polyomino S''); the king-connected and disconnected $S$ appear on the page
only as Plover's separate remark. The page does not impose a condition on the common shape $T$, and
neither do we.

The table ``Pentomino Solutions'' is for copies with reflections allowed. This is consistent with the
page: the pair I and F has the value $5$ there, while the non-flip table has ``?'' for I and F and for
I and F$'$. Under this reading our brute-force search reproduces every entry of the table that is at most
$8$ (Section~\ref{sec:checks}).

\subsection{Normal form}\label{ssec:normal}
Suppose $S$ works for $(P_1,P_2)$. Applying $h_1^{-1}$ to \eqref{eq:tiling} we may assume $h_1=\mathrm{id}$.
Put $S_1=h_2(S)$, $S_2=h_4(S)$, $P_2'=h_3(P_2)$ and $g=h_2h_4^{-1}\in\G$. Then
\begin{equation}\label{eq:normal}
T=P_1\sqcup S_1=P_2'\sqcup S_2,\qquad g(S_2)=S_1,
\end{equation}
$S_1$ is a copy of $S$, and $S_1$ is edge-connected if and only if $S$ is. Conversely, \eqref{eq:normal}
with a finite $T$, a copy $P_2'$ of $P_2$ and $g\in\G$ shows that $S=S_1$ works. If $P_1$ is not a copy of
$P_2$, then $g\ne\mathrm{id}$, since $g=\mathrm{id}$ gives $S_1=S_2$ and $P_1=T\setminus S_1=P_2'$. In
the non-flip version $g$ is direct and $P_2'$ is a direct copy.

\subsection{Types of isometries}\label{ssec:types}
Every $g\in\G\setminus\{\mathrm{id}\}$, $g(p)=Ap+b$, is of one of five kinds.
\begin{itemize}
\item $A=I$: a \emph{translation} by $v=b\ne0$; infinite order.
\item $A$ a rotation by $\pm90^\circ$: a \emph{quarter-turn} about a point $c$; order $4$.
\item $A=-I$: a \emph{half-turn} about $b/2$; order $2$.
\item $A$ a reflection matrix: then $A^2=I$ and $g^2(p)=p+u$ with $u=b+Ab\in\Z^2$, and $Au=u$. If $u=0$,
  $g$ is a \emph{reflection} (order $2$). If $u\ne0$, $g$ is a \emph{glide reflection}: $g=\tau_w\circ\sigma$
  with $\sigma$ the reflection in a line $\ell$ parallel to $u$ and $\tau_w$ the translation by
  $w=u/2$; infinite order. Since $u$ is a nonzero integer vector fixed by $A$, it is $(2b_1,0)$,
  $(0,2b_2)$ or a nonzero multiple of $(1,\pm1)$, so $|w|\ge 1/\sqrt2>1/2$.
\end{itemize}

\section{The disconnected configuration}\label{sec:plover}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.52]
\fill[xcol] (-0.50,-0.50) rectangle ++(1,1);
\fill[xcol] (0.50,-0.50) rectangle ++(1,1);
\fill[xcol] (-1.50,-0.50) rectangle ++(1,1);
\fill[xcol] (-0.50,0.50) rectangle ++(1,1);
\fill[xcol] (-0.50,-1.50) rectangle ++(1,1);
\fill[scol] (-1.50,-1.50) rectangle ++(1,1);
\fill[scol] (0.50,-1.50) rectangle ++(1,1);
\fill[scol] (0.50,-2.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (-0.50,-0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (0.50,-0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (-1.50,-0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (-0.50,0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (-0.50,-1.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (-1.50,-1.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (0.50,-1.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (0.50,-2.50) rectangle ++(1,1);
\draw[line width=1.4pt] (1.50,-0.50)--(1.50,0.50);
\draw[line width=1.4pt] (0.50,0.50)--(1.50,0.50);
\draw[line width=1.4pt] (-1.50,-0.50)--(-1.50,0.50);
\draw[line width=1.4pt] (-1.50,0.50)--(-0.50,0.50);
\draw[line width=1.4pt] (0.50,0.50)--(0.50,1.50);
\draw[line width=1.4pt] (-0.50,0.50)--(-0.50,1.50);
\draw[line width=1.4pt] (-0.50,1.50)--(0.50,1.50);
\draw[line width=1.4pt] (-0.50,-1.50)--(0.50,-1.50);
\draw[line width=1.4pt] (-1.50,-1.50)--(-1.50,-0.50);
\draw[line width=1.4pt] (-1.50,-1.50)--(-0.50,-1.50);
\draw[line width=1.4pt] (1.50,-1.50)--(1.50,-0.50);
\draw[line width=1.4pt] (1.50,-2.50)--(1.50,-1.50);
\draw[line width=1.4pt] (0.50,-2.50)--(0.50,-1.50);
\draw[line width=1.4pt] (0.50,-2.50)--(1.50,-2.50);
\node at (0,-3.1) {$X\sqcup S$};
\node at (2.5,-0.5) {\Large $=$};
\fill[ncol] (4.50,-0.50) rectangle ++(1,1);
\fill[scol] (5.50,-0.50) rectangle ++(1,1);
\fill[scol] (3.50,-0.50) rectangle ++(1,1);
\fill[ncol] (4.50,0.50) rectangle ++(1,1);
\fill[ncol] (4.50,-1.50) rectangle ++(1,1);
\fill[scol] (3.50,-1.50) rectangle ++(1,1);
\fill[ncol] (5.50,-1.50) rectangle ++(1,1);
\fill[ncol] (5.50,-2.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (4.50,-0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (5.50,-0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (3.50,-0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (4.50,0.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (4.50,-1.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (3.50,-1.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (5.50,-1.50) rectangle ++(1,1);
\draw[white,line width=0.6pt] (5.50,-2.50) rectangle ++(1,1);
\draw[line width=1.4pt] (6.50,-0.50)--(6.50,0.50);
\draw[line width=1.4pt] (5.50,0.50)--(6.50,0.50);
\draw[line width=1.4pt] (3.50,-0.50)--(3.50,0.50);
\draw[line width=1.4pt] (3.50,0.50)--(4.50,0.50);
\draw[line width=1.4pt] (5.50,0.50)--(5.50,1.50);
\draw[line width=1.4pt] (4.50,0.50)--(4.50,1.50);
\draw[line width=1.4pt] (4.50,1.50)--(5.50,1.50);
\draw[line width=1.4pt] (4.50,-1.50)--(5.50,-1.50);
\draw[line width=1.4pt] (3.50,-1.50)--(3.50,-0.50);
\draw[line width=1.4pt] (3.50,-1.50)--(4.50,-1.50);
\draw[line width=1.4pt] (6.50,-1.50)--(6.50,-0.50);
\draw[line width=1.4pt] (6.50,-2.50)--(6.50,-1.50);
\draw[line width=1.4pt] (5.50,-2.50)--(5.50,-1.50);
\draw[line width=1.4pt] (5.50,-2.50)--(6.50,-2.50);
\node at (5.0,-3.1) {$N'\sqcup S'$};
\fill[black!8] (10.00,-0.50) rectangle ++(1,1);
\fill[black!8] (11.00,-0.50) rectangle ++(1,1);
\fill[black!8] (9.00,-0.50) rectangle ++(1,1);
\fill[black!8] (10.00,0.50) rectangle ++(1,1);
\fill[black!8] (10.00,-1.50) rectangle ++(1,1);
\fill[black!8] (9.00,-1.50) rectangle ++(1,1);
\fill[black!8] (11.00,-1.50) rectangle ++(1,1);
\fill[black!8] (11.00,-2.50) rectangle ++(1,1);
\draw[black!35,line width=0.6pt] (10.00,-0.50) rectangle ++(1,1);
\draw[black!35,line width=0.6pt] (11.00,-0.50) rectangle ++(1,1);
\draw[black!35,line width=0.6pt] (9.00,-0.50) rectangle ++(1,1);
\draw[black!35,line width=0.6pt] (10.00,0.50) rectangle ++(1,1);
\draw[black!35,line width=0.6pt] (10.00,-1.50) rectangle ++(1,1);
\draw[black!35,line width=0.6pt] (9.00,-1.50) rectangle ++(1,1);
\draw[black!35,line width=0.6pt] (11.00,-1.50) rectangle ++(1,1);
\draw[black!35,line width=0.6pt] (11.00,-2.50) rectangle ++(1,1);
\draw[line width=1.4pt] (12.00,-0.50)--(12.00,0.50);
\draw[line width=1.4pt] (11.00,0.50)--(12.00,0.50);
\draw[line width=1.4pt] (9.00,-0.50)--(9.00,0.50);
\draw[line width=1.4pt] (9.00,0.50)--(10.00,0.50);
\draw[line width=1.4pt] (11.00,0.50)--(11.00,1.50);
\draw[line width=1.4pt] (10.00,0.50)--(10.00,1.50);
\draw[line width=1.4pt] (10.00,1.50)--(11.00,1.50);
\draw[line width=1.4pt] (10.00,-1.50)--(11.00,-1.50);
\draw[line width=1.4pt] (9.00,-1.50)--(9.00,-0.50);
\draw[line width=1.4pt] (9.00,-1.50)--(10.00,-1.50);
\draw[line width=1.4pt] (12.00,-1.50)--(12.00,-0.50);
\draw[line width=1.4pt] (12.00,-2.50)--(12.00,-1.50);
\draw[line width=1.4pt] (11.00,-2.50)--(11.00,-1.50);
\draw[line width=1.4pt] (11.00,-2.50)--(12.00,-2.50);
\fill[xcol!90!black] (10.50,0.00) circle (2.2pt);
\fill[xcol!90!black] (11.50,0.00) circle (2.2pt);
\fill[xcol!90!black] (9.50,0.00) circle (2.2pt);
\fill[xcol!90!black] (10.50,1.00) circle (2.2pt);
\fill[xcol!90!black] (10.50,-1.00) circle (2.2pt);
\draw[ncol!80!black,line width=1.1pt] (10.50,1.00) circle (4.2pt);
\draw[ncol!80!black,line width=1.1pt] (10.50,0.00) circle (4.2pt);
\draw[ncol!80!black,line width=1.1pt] (10.50,-1.00) circle (4.2pt);
\draw[ncol!80!black,line width=1.1pt] (11.50,-1.00) circle (4.2pt);
\draw[ncol!80!black,line width=1.1pt] (11.50,-2.00) circle (4.2pt);
\draw[->,>=stealth,line width=0.8pt,shorten >=4.5pt,shorten <=3pt] (11.50,0.00) to[bend right=25] (9.50,-1.00);
\draw[->,>=stealth,line width=0.8pt,shorten >=4.5pt,shorten <=3pt] (9.50,-1.00) to[bend right=25] (11.50,-2.00);
\draw[->,>=stealth,line width=0.8pt,shorten >=4.5pt,shorten <=3pt] (9.50,0.00) to[bend left=25] (11.50,-1.00);
\node at (10.5,-3.1) {chains of $g$};
\end{tikzpicture}
\caption{The unique solution with disconnected $S$ (Proposition~\ref{prop:disc}), as on Friedman's page
(picture \texttt{S5+X5}, credited to Corey Plover). Left: $T=X\sqcup S$ (blue $X$, green $S$).
Middle: $T=N'\sqcup S'$ (orange $N'$, green $S'$). Right: the chains of the glide reflection
$g(x,y)=(-x,y-1)$, which maps $S'$ onto $S$; dots mark the cells of $X$, rings the cells of $N'$.}
\label{fig:plover}
\end{figure}

In the coordinates of Figure~\ref{fig:plover},
\begin{align*}
S&=\{(-1,-1),(1,-1),(1,-2)\},\\
N'&=\{(0,1),(0,0),(0,-1),(1,-1),(1,-2)\},\\
S'&=\{(-1,0),(-1,-1),(1,0)\}.
\end{align*}
$X$ and $S$ are disjoint, $N'$ is a copy of $N$, $T=X\cup S=N'\sqcup S'$ has eight cells, and the glide
reflection $g(x,y)=(-x,y-1)$ maps $S'$ onto $S$. The cell $(-1,-1)$ of $S$ and the domino
$\{(1,-1),(1,-2)\}$ do not touch, not even at a corner. In the language of Section~\ref{sec:lemmas}, the
chains are $(1,0)\to(-1,-1)\to(1,-2)$ and $(-1,0)\to(1,-1)$, and the cells $(0,0)$, $(0,1)$, $(0,-1)$ of
$X$ lie in $N'$ (chains of length $0$). All of this is checked by a short program
(\texttt{paper\_checks\_v1.py}); Lean checks the mirror image of this configuration (Section~\ref{sec:lean}).

\section{Chains, bounds and orbits}\label{sec:lemmas}

Throughout this section $P_1,P_2$ are finite sets of cells of the same size $n$, $P_1$ is not a copy
of $P_2$ (not a direct copy, in the non-flip version), and \eqref{eq:normal} holds with $g\ne\mathrm{id}$.

\begin{lemma}[chains and cycles]\label{lem:chains}
For every $x\in P_1$ there is a unique $k_x\ge0$ such that the cells $g^t(x)$, $0\le t\le k_x$, are
distinct cells of $T$, $g^t(x)\notin P_1$ for $1\le t\le k_x$, $g^t(x)\notin P_2'$ for $0\le t<k_x$, and
$g^{k_x}(x)\in P_2'$. The \emph{chains} $C_x=\{g^t(x):0\le t\le k_x\}$ are pairwise disjoint,
$P_2'=\{g^{k_x}(x):x\in P_1\}$, and $T\setminus\bigcup_xC_x$ is a union of finite $g$-orbits contained in
$T\setminus(P_1\cup P_2')$.

Conversely, let $g\in\G$ and $k:P_1\to\Z_{\ge0}$ be such that $P_2'=\{g^{k_x}(x)\}$ is a copy of $P_2$, the
sets $C_x$ satisfy the conditions above and are pairwise disjoint, and let $O$ be a finite union of
finite $g$-orbits disjoint from all $C_x$. Then $T=\bigcup_xC_x\cup O$ satisfies \eqref{eq:normal} with
$S_1=T\setminus P_1$ and $S_2=T\setminus P_2'$.
\end{lemma}

\begin{proof}
Draw an arrow $c\to g(c)$ from every $c\in S_2=T\setminus P_2'$. Its head lies in $g(S_2)=S_1\subseteq
T$. A cell of $T$ has an outgoing arrow if and only if it is not in $P_2'$, and an incoming arrow if
and only if it lies in $S_1=T\setminus P_1$; it has at most one of each, since $g$ is injective. A finite
directed graph in which every vertex has in- and out-degree at most one is a disjoint union of directed
paths and directed cycles. A path starts at a vertex without incoming arrow, that is in $P_1$, ends at a
vertex without outgoing arrow, that is in $P_2'$, and its inner vertices lie in neither set; a cycle
avoids $P_1\cup P_2'$ and is a finite $g$-orbit. Every $x\in P_1$ starts exactly one path, which is
$x,g(x),\dots,g^{k_x}(x)$ for some $k_x$; the paths are disjoint, so their $n$ end points are $n$
distinct cells of $P_2'$, which is all of $P_2'$. (A path of length $0$ is a cell of $P_1\cap P_2'$.)

For the converse, $T\setminus P_2'$ consists of the cells $g^t(x)$ with $0\le t<k_x$ together with $O$,
and $T\setminus P_1$ consists of the cells $g^t(x)$ with $1\le t\le k_x$ together with $O$; $g$ maps the
first set onto the second.
\end{proof}

So a solution is given by $g$, the vector $k=(k_x)_{x\in P_1}$ and the set $O$ of added orbits. Shifting
all $k_x$ by the same amount changes $P_2'$ by a power of $g$.

\begin{lemma}[bounds]\label{lem:bounds}
Let $o\in\R^2$, $\rho=\max_{x\in P_1}|x-o|$, $D$ the diameter of $P_2$ (Euclidean, cell centres) and
$L=D+2\rho$. If $x,x'\in P_1$ and $m=k_x-k_{x'}\ge0$, then $|g^m(o)-o|\le L$. The $k_x$ are not all
equal; let $K=\max k-\min k\ge1$. Then, according to the type of $g$:
\begin{enumerate}[label=(\alph*)]
\item half-turn or reflection: $k_x\in\{0,1\}$ and $|g(o)-o|\le L$;
\item quarter-turn: $k_x\in\{0,1,2,3\}$ and $|g(o)-o|\le L$;
\item translation by $v$: $|v|\le L$ and $K\le\lfloor L\rfloor$;
\item glide reflection, some $k_x-k_{x'}$ odd: $|g(o)-o|\le L$ and $K\le\lfloor 2L\rfloor$;
\item glide reflection, all $k_x$ of the same parity $q$: with $u$ as in Section~\ref{ssec:types} and
  $j_x=(k_x-q)/2$, the set $\{x+j_xu:x\in P_1\}$ is a copy of $P_2$, $|u|\le L$ and $\max j-\min j\le\lfloor L\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
The cells $g^{k_x}(x)$ and $g^{k_{x'}}(x')$ lie in $P_2'$, so their distance is at most $D$. Applying
the isometry $g^{-k_{x'}}$ gives $|g^m(x)-x'|\le D$, and
$|g^m(o)-o|\le|g^m(o)-g^m(x)|+|g^m(x)-x'|+|x'-o|\le\rho+D+\rho$. If all $k_x$ equal $k$, then
$P_2'=g^k(P_1)$ is a copy of $P_1$ (a direct copy if $g$ is direct), which is excluded. Taking $x,x'$
with $k_x=\max k$, $k_{x'}=\min k$ gives $|g^K(o)-o|\le L$.

(a) $g^2=\mathrm{id}$ and the cells of a chain are distinct, so $k_x\le1$; then $K=1$.
(b) Similarly $k_x\le3$, and $K\in\{1,2,3\}$. Let $c$ be the centre and $r=|o-c|$. Then
$|g(o)-o|=|g^3(o)-o|=\sqrt2\,r$ and $|g^2(o)-o|=2r$. If $K\in\{1,3\}$ we get $\sqrt2\,r\le L$; if $K=2$
we get $2r\le L$, so $\sqrt2\,r\le L/\sqrt2$. In both cases $|g(o)-o|\le L$.
(c) $g^K(o)-o=Kv$, so $K|v|\le L$; as $K\ge1$ and $|v|\ge1$, $|v|\le L$ and $K\le L$.
(d) Write $g=\tau_w\circ\sigma$. For even $m$, $g^m(o)-o=mw$. For odd $m$,
$g^m=\tau_{(m-1)w}\circ g$ and $g(o)-o=w+(\sigma(o)-o)$ with $\sigma(o)-o\perp w$, so
$|g^m(o)-o|^2=m^2|w|^2+|\sigma(o)-o|^2\ge|g(o)-o|^2$. An odd difference $m$ thus gives $|g(o)-o|\le L$.
In all cases $|g^m(o)-o|\ge m|w|$, so $K|w|\le L$ and, as $|w|>1/2$, $K<2L$.
(e) $g^2$ is the translation by $u$, so $g^{k_x}(x)=g^q(x+j_xu)$ and $\{x+j_xu\}=g^{-q}(P_2')$ is a copy
of $P_2$. Here $K\ge2$ is even and $|g^K(o)-o|=(K/2)|u|\le L$; since $|u|\ge1$, $|u|\le L$ and
$K/2\le L$.
\end{proof}

In case (e) the distance from $o$ to the axis of $g$ is not bounded, but the set $\{x+j_xu\}$ is exactly
what case (c) produces for the translation by $u$. So case (e) is excluded whenever no translation
$v$ with $|v|\le L$ and no exponent vector of spread at most $\lfloor L\rfloor$ make $\{x+j_xv\}$ a copy of
$P_2$.

\begin{lemma}[shared orbits]\label{lem:orbit}
Let $g$ have infinite order and $x\ne x'$ be cells of $P_1$ with $x'=g^s(x)$ for some $s\ge1$. Then
$k_x\le s-1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:chains}, $g^t(x)\notin P_1$ for $1\le t\le k_x$. If $k_x\ge s$, the cell
$g^s(x)=x'\in P_1$ would be such a cell.
\end{proof}

For an isometry of infinite order, call the vector $e=k-\min k$ the \emph{pattern} of $k$. For a
translation, whether $P_2'$ is a copy of $P_2$ depends only on $e$; for a glide reflection, only on $e$
and the parity of $\min k$, since shifting $k$ by $2$ moves $P_2'$ by $g^2$. Lemma~\ref{lem:orbit} bounds
$\min k\le s-1-e_x$ whenever some cell $x$ of $P_1$ reaches another cell of $P_1$ along its orbit.

\begin{lemma}[no cycles]\label{lem:nocycle}
If $g$ is a translation or a glide reflection, then $g$ has no finite orbit. Hence $T=\bigcup_xC_x$ and
$S_1=\{g^t(x):x\in P_1,\ 1\le t\le k_x\}$ is determined by $g$ and $k$.
\end{lemma}

\begin{proof}
A translation by $v\ne0$ moves every point by $nv\ne0$ after $n$ steps. For a glide reflection,
$g^{2n}(p)=p+nu\ne p$ for $n\ge1$, and $g^{2n+1}(p)=p$ would give $g^{4n+2}(p)=p$. Lemma~\ref{lem:chains}
finishes the proof.
\end{proof}

\section{The finite certificate}\label{sec:cert}

We now take $P_1=X$ and $P_2=N$ with reflections allowed. Let $o$ be the centre of $X$. Then $\rho=1$,
$D=\sqrt{10}$ (the distance between $(0,0)$ and $(1,3)$) and $L=2+\sqrt{10}\approx5.162$, so
$\lfloor L\rfloor=5$, $\lfloor2L\rfloor=10$ and $\sqrt2L\approx7.301$. Lemmas~\ref{lem:chains}--\ref{lem:nocycle}
leave finitely many cases, and the program \texttt{certify\_v2.py} runs through them. It uses $\sqrt2L$
in place of $L$ for the bound on $|g(o)-o|$, which only enlarges the search; in its coordinates
$o=(1,-1)$, and it searches $b$ in the box $|b|_\infty\le11$, which contains every $g$ with
$|g(o)-o|\le\sqrt2L$. A \emph{candidate} is a pair $(g,k)$ for which $\{g^{k_x}(x)\}$ is a copy of $N$.

\begin{enumerate}[label=(\roman*)]
\item \emph{Finite order} (Lemma~\ref{lem:bounds}(a),(b)): all $g\ne\mathrm{id}$ of finite order with
  $|g(o)-o|\le\sqrt2L$, and all $k$ with $0\le k_x\le\operatorname{ord}(g)-1$.
\item \emph{Translations} (Lemma~\ref{lem:bounds}(c),(e)): all translations $v$ with $|v|\le L$ and all
  patterns with $\min k=0$ and $\max k\le5$.
\item \emph{Glide reflections} (Lemma~\ref{lem:bounds}(d)): all glide reflections with $|g(o)-o|\le\sqrt2L$, and
  all pairs (pattern, parity of $\min k$) with $\max e\le10$. For every such family that gives a copy of
  $N$ the program looks for two cells of $X$ on one orbit and takes the bound of Lemma~\ref{lem:orbit};
  a family without such a pair would be reported as \emph{open}. It then runs through every $\min k$ of
  the right parity up to that bound, checks the conditions of Lemma~\ref{lem:chains} and, for the
  chains that pass, tests whether $S_1$ of Lemma~\ref{lem:nocycle} is edge-connected.
\end{enumerate}
The program reports the case analysis as complete only if there is no open family and no translation
candidate (the latter is what case (e) needs); otherwise it stops with an ``undecided'' verdict.

\begin{table}[ht]
\centering
\caption{The run of \texttt{certify\_v2.py} for X and N, reflections allowed
(log \texttt{certify\_open\_v2.log}). The search ranges are: (i) $|g(o)-o|\le7.301$ and
$k_x\le\operatorname{ord}(g)-1$; (ii) $|v|\le5.162$ and spread $\le5$; (iii) $|g(o)-o|\le7.301$ and
spread $\le10$. In (iii) all $576$ families have a shared orbit (no open family);
the bounds of Lemma~\ref{lem:orbit} leave $8$ exponent vectors, all of which satisfy the chain conditions.}
\label{tab:cert}
\small
\begin{tabular}{lrrrr}
\toprule
case & isometries & candidates & chains valid & $S$ connected\\
\midrule
(i) finite order & $583$ & $0$ & $0$ & $0$\\
(ii) translations & $88$ & $0$ & -- & --\\
(iii) glide reflections & $656$ & $576$ families & $8$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of the Main Theorem]
Suppose $S$ works. Bring it to the normal form \eqref{eq:normal} with $P_1=X$, $P_2'$ a copy of $N$ and
$g\ne\mathrm{id}$ (Section~\ref{ssec:normal}; $X$ is not a copy of $N$). Let $k$ be the vector of
Lemma~\ref{lem:chains}. If $g$ has finite order, $(g,k)$ is a candidate of (i), and there is none. If $g$
is a translation, or a glide reflection with all $k_x$ of one parity, Lemma~\ref{lem:bounds}(c),(e)
produce a candidate of (ii), and there is none. If $g$ is a glide reflection with mixed parities, the
pattern and parity of $k$ form one of the $576$ families of (iii), and by Lemma~\ref{lem:orbit} $\min k$
is at most the bound used by the program; so $k$ is one of the $8$ exponent vectors that the program
examines. By Lemma~\ref{lem:nocycle}, $S_1$ is the set computed by the program, and in all $8$ cases it
has three cells and is not edge-connected. So $S$ is not edge-connected, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:disc}]
The proof above never used that $S$ is connected before its last sentence. So every finite $S$ for which
\eqref{eq:tiling} holds comes from one of the $8$ configurations of (iii), and by the converse part of
Lemma~\ref{lem:chains} each of them is a solution. Their eight shapes $T$ are the images of one
eight-cell shape under the eight symmetries of $X$, and each $S$ has three cells and is neither
edge-connected nor king-connected (\texttt{certify\_open\_v2.log} and \texttt{paper\_checks\_v1.log}).
The shape is the one of Figure~\ref{fig:plover}. The independent method of Section~\ref{sec:checks}(a)
finds the same eight shapes $T$ and no other.
\end{proof}

Corollary~\ref{cor:table} is the Main Theorem read in Friedman's terms. Proposition~\ref{prop:disc}
rests on the program, not on Lean: the formalization proves only the Main Theorem, and that Plover's
$S$ satisfies the tiling equation and is disconnected.

\section{Independent checks}\label{sec:checks}

\emph{(a) Forced closure} (\texttt{closure\_v2.c}). This program does not use chains or patterns. For
each $g\ne\mathrm{id}$ with $|b|_\infty\le12$ and each copy $P_2'$ of $N$ (eight orientations,
translations $|t|_\infty\le16$), it builds the smallest set that must lie in $T$: a cell of $T\setminus
P_2'$ forces $g(c)\in T$, and a cell of $T\setminus X$ forces $g^{-1}(c)\in T$. The smallest such set is a
solution exactly when no forced cell lands in $X$ (forwards) or in $P_2'$ (backwards). For $g$ of
infinite order, the linear function $\ell(p)=\langle u,p\rangle$ with $u$ the translation part of $g^2$
satisfies $\ell(g(p))=\ell(p)+\langle u,b\rangle$ with $\langle u,b\rangle>0$; a forced cell outside
$P_2'$ with $\ell$ above $\max\ell(P_2')$ (or outside $X$ with $\ell$ below $\min\ell(X)$) forces infinitely
many cells, and the case is recorded as \emph{infinite}. Any case that leaves the box without this
certificate is counted as \emph{undecided}.

\begin{table}[ht]
\centering
\caption{Forced closure for X and N. None of the $8$ solutions has $g$ of finite order; they are the
eight shapes of Proposition~\ref{prop:disc}. Logs: \texttt{closure\_XS\_B12\_T16\_v2.log} and
\texttt{closure\_XS\_B16\_T24\_v2.log}.}
\label{tab:closure}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
\toprule
box & cases & inconsist. & infinite & solutions & conn. & undecided\\
\midrule
$|b|\le12$, $|t|\le16$ & $43\,551\,288$ & $18\,248\,175$ & $25\,303\,105$ & $8$ & $0$ & $0$\\
$|b|\le16$, $|t|\le24$ & $167\,320\,888$ & $68\,183\,259$ & $99\,137\,621$ & $8$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

That the boxes are large enough rests on Lemmas~\ref{lem:bounds} and~\ref{lem:orbit}; within the boxes
every case is decided. As positive controls the same program, run on pairs with known solutions, gives
smallest connected $S$ of sizes $5$, $7$, $4$ and $5$ for I--X, L--X, W--T and V--X, as in the table
(\texttt{closure\_sanity\_v2.log}). For U--X the smallest forced set is never connected; there the
connected solutions need added finite orbits, which the closure does not add.

\emph{(b) Brute force} (\texttt{brute.c}). This program uses none of the lemmas. It generates every free
polyomino $S$ with $n$ cells and tests all placements of $X$, $N$ and the copies of $S$. For
$n=1,\dots,14$ it finds no solution; at $n=14$ it tests all $901\,971$ free polyominoes (the counts agree
with OEIS A000105 \cite{OEIS}). The run took 12 min 40 s (\texttt{brute\_SX\_n14\_v2.log}). The
reviewer's own brute-force program, written separately, found no solution for $n\le15$
($3\,426\,576$ free polyominoes at $n=15$; \texttt{review/v1/rbrute\_XN\_flip\_n15.log}).

\emph{(c) A second chain search.} The program \texttt{review/v1/rchain.py} of the reviewer enumerates the
placements of $N$ instead of exponent vectors, over all $6\,727$ isometries $g\ne\mathrm{id}$ with
$|b|_\infty\le14$ and exponents up to $16$. It finds no candidate among reflections, half-turns,
quarter-turns and translations, $12$ glide reflections with candidates, $576$ families, $8$ valid chain
configurations and $0$ with connected $S$
(\texttt{review/v1/rchain\_XN\_flip.log}).

\emph{(d) The whole tables.} \texttt{table\_full\_v2.py} reads both tables from the saved page and checks
every entry: $66$ entries of the first table and $153$ of the non-flip table. For a numerical entry
$v\le8$ the brute-force minimum must equal $v$ ($64$ and $143$ entries); for every numerical entry the
chain search must find some $S$; for an entry ``?'' the certificate must report no solution, no open
family and no translation candidate. There are $0$ mismatches (\texttt{table\_full\_flip\_v2.log},
\texttt{table\_full\_noflip\_v2.log}). The entries $23$ (U--X in the first table; U--X, V--X and W--X in the
non-flip table) were only checked to have some solution, not their minimum.

\emph{(e) The certificate does not err towards ``impossible''.} On eleven pairs that have solutions
(\texttt{certify\_sanity\_v2.log}), \texttt{certify\_v2.py} either finds solutions (U--X, V--X with
reflections; I--U, U--X, V--X, W--X without) or reports open families and hence ``undecided'' (L--X, W--T,
I--F with reflections; I--X, Z--X without). In no case does it report ``impossible''.

\section{The Lean formalization}\label{sec:lean}

The Main Theorem is formalized in Lean~4 with Mathlib in the directory \texttt{lean/} of the repository,
$1\,410$ lines in eight files (toolchain \texttt{leanprover/lean4:v4.37.0-rc1}; Mathlib at its tag
\texttt{v4.37.0-rc1}, commit \texttt{31ce06e}, as pinned in \texttt{lake-manifest.json}). The statement, in \texttt{Problem4/Final.lean}, is
\begin{flushleft}\small\frenchspacing
\texttt{theorem no\_solution (S : Finset Cell) (hS : EdgeConnected S)}\\
\texttt{\ \ \ \ (h1 h2 h3 h4 : LIso) :}\\
\texttt{\ \ $\lnot$ (Disjoint (Xset.image h1.app) (S.image h2.app) $\land$}\\
\texttt{\ \ \ \ Disjoint (Nset.image h3.app) (S.image h4.app) $\land$}\\
\texttt{\ \ \ \ Xset.image h1.app $\cup$ S.image h2.app =}\\
\texttt{\ \ \ \ \ \ Nset.image h3.app $\cup$ S.image h4.app)}
\end{flushleft}
in the namespace \texttt{P4}. The command \texttt{\#print axioms P4.no\_solution} reports
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, the standard axioms (log \texttt{lean/build\_all\_m5.log}).
The code contains no \texttt{sorry}, no \texttt{admit}, no declared axiom and no \texttt{native\_decide};
the theorem has no hypotheses beyond those displayed.

\subsection*{Definitions a reader must check} Lean guarantees the proof, not that the statement
says what the problem asks. The statement uses only these definitions (\texttt{Basic.lean},
\texttt{Final.lean}) and Mathlib's \texttt{Finset}, \texttt{Disjoint}, \texttt{image} and $\cup$:
\begin{itemize}
\item \texttt{Cell := $\Z\times\Z$}.
\item \texttt{lin a p} for \texttt{a} $<8$: the maps $(x,y)\mapsto(x,y)$, $(-y,x)$, $(-x,-y)$, $(y,-x)$,
  $(-x,y)$, $(x,-y)$, $(y,x)$, $(-y,-x)$, that is the eight matrices of $\Dm$.
\item \texttt{LIso}: a structure with \texttt{a} $<8$ and \texttt{b : Cell}; \texttt{h.app p = lin h.a p + h.b}.
  These are exactly the elements of $\G$.
\item \texttt{Xset = \{(0,0),(1,0),(-1,0),(0,1),(0,-1)\}} and\\
  \texttt{Nset = \{(0,0),(0,1),(0,2),(1,2),(1,3)\}}, the sets $X$ and $N$ of Figure~\ref{fig:XN}.
\item \texttt{adj p q}: $|p_1-q_1|+|p_2-q_2|=1$; \texttt{EdgeConnected S}: $S$ is nonempty and any two
  cells of $S$ are related by the reflexive--transitive closure of ``both in $S$ and \texttt{adj}''.
\end{itemize}
$S$ is any \texttt{Finset}, so its size is not bounded; $T$ does not occur in the statement.

\subsection*{What is formalized} The proof first applies the inverse of \texttt{h1} and reaches the normal
form \eqref{eq:normal} (\texttt{Sol} in \texttt{Main.lean}, theorem \texttt{main\_normalized}). It then
proves Lemma~\ref{lem:chains} (\texttt{Sol.chain}), the bounds of Lemma~\ref{lem:bounds} including the
reduction of case (e) to translations (\texttt{Bounds.lean}, \texttt{Closed.lean}), Lemma~\ref{lem:orbit},
and Lemma~\ref{lem:nocycle} for glide reflections (\texttt{glide\_aperiodic}). The bounds are re-derived
in the maximum norm with $X$ centred at the origin: $|b|_\infty\le8$, and the exponents minus their
minimum are at most $10$ for translations and glide reflections, $3$ for quarter-turns and $1$ for
half-turns and reflections (\texttt{Check.lean}). The finite part is a Boolean function \texttt{coreA a}
for each linear part \texttt{a}; it replaces ``is a copy of $N$'' by necessary conditions (one cell and
one orientation account for the other four cells, no cell is isolated, all differences occur inside a
copy of $N$), and for each glide reflection that passes them it checks a certificate: two cells of $X$ on
one orbit, and for every admissible shift either a violated chain condition or an isolated cell of $S$.
Its soundness is proved in Lean (\texttt{CoreSound.lean}), and the eight values \texttt{coreA 0},
\dots, \texttt{coreA 7} are evaluated by the kernel with \texttt{decide +kernel}
(\texttt{Kernel.lean}); the build of this part took 4 min 3 s (\texttt{lean/build\_kernel\_m5.log}).

\subsection*{Non-vacuity} \texttt{plover\_equation} checks that for the three-cell set
\texttt{Splover = \{(-1,-2),(-1,-1),(1,-1)\}} (the mirror image of the $S$ in Figure~\ref{fig:plover}) and
explicit isometries the three conditions of the statement hold, and \texttt{plover\_not\_connected} that
this set is not edge-connected. So the hypothesis \texttt{hS} is what the theorem uses.

\subsection*{What is not formalized} Proposition~\ref{prop:disc} beyond this one example (the
classification of all disconnected solutions); Proposition~\ref{prop:noflip}; the checks of
Section~\ref{sec:checks}; and the reading of Friedman's problem in Section~\ref{sec:setting}.

\section{The non-flip table}\label{sec:noflip}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.32]
\fill[black!15] (-0.50,-0.50) rectangle ++(1,1);
\fill[black!15] (0.50,-0.50) rectangle ++(1,1);
\fill[black!15] (1.50,-0.50) rectangle ++(1,1);
\fill[black!15] (2.50,-0.50) rectangle ++(1,1);
\fill[black!15] (3.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (-0.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (0.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (1.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (2.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (3.50,-0.50) rectangle ++(1,1);
\draw[line width=1.4pt] (-0.50,-0.50)--(-0.50,0.50);
\draw[line width=1.4pt] (-0.50,0.50)--(0.50,0.50);
\draw[line width=1.4pt] (-0.50,-0.50)--(0.50,-0.50);
\draw[line width=1.4pt] (0.50,0.50)--(1.50,0.50);
\draw[line width=1.4pt] (0.50,-0.50)--(1.50,-0.50);
\draw[line width=1.4pt] (1.50,0.50)--(2.50,0.50);
\draw[line width=1.4pt] (1.50,-0.50)--(2.50,-0.50);
\draw[line width=1.4pt] (2.50,0.50)--(3.50,0.50);
\draw[line width=1.4pt] (2.50,-0.50)--(3.50,-0.50);
\draw[line width=1.4pt] (4.50,-0.50)--(4.50,0.50);
\draw[line width=1.4pt] (3.50,0.50)--(4.50,0.50);
\draw[line width=1.4pt] (3.50,-0.50)--(4.50,-0.50);
\node at (2.00,-4.2) {$I$};
\fill[black!15] (6.50,-0.50) rectangle ++(1,1);
\fill[black!15] (7.50,-0.50) rectangle ++(1,1);
\fill[black!15] (5.50,-1.50) rectangle ++(1,1);
\fill[black!15] (6.50,-1.50) rectangle ++(1,1);
\fill[black!15] (6.50,-2.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (6.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (7.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (5.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (6.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (6.50,-2.50) rectangle ++(1,1);
\draw[line width=1.4pt] (6.50,-0.50)--(6.50,0.50);
\draw[line width=1.4pt] (6.50,0.50)--(7.50,0.50);
\draw[line width=1.4pt] (8.50,-0.50)--(8.50,0.50);
\draw[line width=1.4pt] (7.50,0.50)--(8.50,0.50);
\draw[line width=1.4pt] (7.50,-0.50)--(8.50,-0.50);
\draw[line width=1.4pt] (5.50,-1.50)--(5.50,-0.50);
\draw[line width=1.4pt] (5.50,-0.50)--(6.50,-0.50);
\draw[line width=1.4pt] (5.50,-1.50)--(6.50,-1.50);
\draw[line width=1.4pt] (7.50,-1.50)--(7.50,-0.50);
\draw[line width=1.4pt] (7.50,-2.50)--(7.50,-1.50);
\draw[line width=1.4pt] (6.50,-2.50)--(6.50,-1.50);
\draw[line width=1.4pt] (6.50,-2.50)--(7.50,-2.50);
\node at (7.00,-4.2) {$F$};
\fill[black!15] (9.50,-0.50) rectangle ++(1,1);
\fill[black!15] (10.50,-0.50) rectangle ++(1,1);
\fill[black!15] (10.50,-1.50) rectangle ++(1,1);
\fill[black!15] (11.50,-1.50) rectangle ++(1,1);
\fill[black!15] (10.50,-2.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (9.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (10.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (10.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (11.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (10.50,-2.50) rectangle ++(1,1);
\draw[line width=1.4pt] (9.50,-0.50)--(9.50,0.50);
\draw[line width=1.4pt] (9.50,0.50)--(10.50,0.50);
\draw[line width=1.4pt] (9.50,-0.50)--(10.50,-0.50);
\draw[line width=1.4pt] (11.50,-0.50)--(11.50,0.50);
\draw[line width=1.4pt] (10.50,0.50)--(11.50,0.50);
\draw[line width=1.4pt] (10.50,-1.50)--(10.50,-0.50);
\draw[line width=1.4pt] (12.50,-1.50)--(12.50,-0.50);
\draw[line width=1.4pt] (11.50,-0.50)--(12.50,-0.50);
\draw[line width=1.4pt] (11.50,-1.50)--(12.50,-1.50);
\draw[line width=1.4pt] (11.50,-2.50)--(11.50,-1.50);
\draw[line width=1.4pt] (10.50,-2.50)--(10.50,-1.50);
\draw[line width=1.4pt] (10.50,-2.50)--(11.50,-2.50);
\node at (11.00,-4.2) {$F'$};
\fill[black!15] (13.50,-0.50) rectangle ++(1,1);
\fill[black!15] (13.50,-1.50) rectangle ++(1,1);
\fill[black!15] (13.50,-2.50) rectangle ++(1,1);
\fill[black!15] (13.50,-3.50) rectangle ++(1,1);
\fill[black!15] (14.50,-3.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (13.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (13.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (13.50,-2.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (13.50,-3.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (14.50,-3.50) rectangle ++(1,1);
\draw[line width=1.4pt] (14.50,-0.50)--(14.50,0.50);
\draw[line width=1.4pt] (13.50,-0.50)--(13.50,0.50);
\draw[line width=1.4pt] (13.50,0.50)--(14.50,0.50);
\draw[line width=1.4pt] (14.50,-1.50)--(14.50,-0.50);
\draw[line width=1.4pt] (13.50,-1.50)--(13.50,-0.50);
\draw[line width=1.4pt] (14.50,-2.50)--(14.50,-1.50);
\draw[line width=1.4pt] (13.50,-2.50)--(13.50,-1.50);
\draw[line width=1.4pt] (13.50,-3.50)--(13.50,-2.50);
\draw[line width=1.4pt] (13.50,-3.50)--(14.50,-3.50);
\draw[line width=1.4pt] (15.50,-3.50)--(15.50,-2.50);
\draw[line width=1.4pt] (14.50,-2.50)--(15.50,-2.50);
\draw[line width=1.4pt] (14.50,-3.50)--(15.50,-3.50);
\node at (14.50,-4.2) {$L$};
\fill[black!15] (17.50,-0.50) rectangle ++(1,1);
\fill[black!15] (17.50,-1.50) rectangle ++(1,1);
\fill[black!15] (17.50,-2.50) rectangle ++(1,1);
\fill[black!15] (16.50,-3.50) rectangle ++(1,1);
\fill[black!15] (17.50,-3.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (17.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (17.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (17.50,-2.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (16.50,-3.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (17.50,-3.50) rectangle ++(1,1);
\draw[line width=1.4pt] (18.50,-0.50)--(18.50,0.50);
\draw[line width=1.4pt] (17.50,-0.50)--(17.50,0.50);
\draw[line width=1.4pt] (17.50,0.50)--(18.50,0.50);
\draw[line width=1.4pt] (18.50,-1.50)--(18.50,-0.50);
\draw[line width=1.4pt] (17.50,-1.50)--(17.50,-0.50);
\draw[line width=1.4pt] (18.50,-2.50)--(18.50,-1.50);
\draw[line width=1.4pt] (17.50,-2.50)--(17.50,-1.50);
\draw[line width=1.4pt] (16.50,-3.50)--(16.50,-2.50);
\draw[line width=1.4pt] (16.50,-2.50)--(17.50,-2.50);
\draw[line width=1.4pt] (16.50,-3.50)--(17.50,-3.50);
\draw[line width=1.4pt] (18.50,-3.50)--(18.50,-2.50);
\draw[line width=1.4pt] (17.50,-3.50)--(18.50,-3.50);
\node at (17.50,-4.2) {$L'$};
\fill[black!15] (20.50,-0.50) rectangle ++(1,1);
\fill[black!15] (19.50,-1.50) rectangle ++(1,1);
\fill[black!15] (20.50,-1.50) rectangle ++(1,1);
\fill[black!15] (19.50,-2.50) rectangle ++(1,1);
\fill[black!15] (19.50,-3.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (20.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (19.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (20.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (19.50,-2.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (19.50,-3.50) rectangle ++(1,1);
\draw[line width=1.4pt] (21.50,-0.50)--(21.50,0.50);
\draw[line width=1.4pt] (20.50,-0.50)--(20.50,0.50);
\draw[line width=1.4pt] (20.50,0.50)--(21.50,0.50);
\draw[line width=1.4pt] (19.50,-1.50)--(19.50,-0.50);
\draw[line width=1.4pt] (19.50,-0.50)--(20.50,-0.50);
\draw[line width=1.4pt] (21.50,-1.50)--(21.50,-0.50);
\draw[line width=1.4pt] (20.50,-1.50)--(21.50,-1.50);
\draw[line width=1.4pt] (20.50,-2.50)--(20.50,-1.50);
\draw[line width=1.4pt] (19.50,-2.50)--(19.50,-1.50);
\draw[line width=1.4pt] (20.50,-3.50)--(20.50,-2.50);
\draw[line width=1.4pt] (19.50,-3.50)--(19.50,-2.50);
\draw[line width=1.4pt] (19.50,-3.50)--(20.50,-3.50);
\node at (20.50,-4.2) {$N$};
\fill[black!15] (22.50,-0.50) rectangle ++(1,1);
\fill[black!15] (22.50,-1.50) rectangle ++(1,1);
\fill[black!15] (23.50,-1.50) rectangle ++(1,1);
\fill[black!15] (23.50,-2.50) rectangle ++(1,1);
\fill[black!15] (23.50,-3.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (22.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (22.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (23.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (23.50,-2.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (23.50,-3.50) rectangle ++(1,1);
\draw[line width=1.4pt] (23.50,-0.50)--(23.50,0.50);
\draw[line width=1.4pt] (22.50,-0.50)--(22.50,0.50);
\draw[line width=1.4pt] (22.50,0.50)--(23.50,0.50);
\draw[line width=1.4pt] (22.50,-1.50)--(22.50,-0.50);
\draw[line width=1.4pt] (22.50,-1.50)--(23.50,-1.50);
\draw[line width=1.4pt] (24.50,-1.50)--(24.50,-0.50);
\draw[line width=1.4pt] (23.50,-0.50)--(24.50,-0.50);
\draw[line width=1.4pt] (24.50,-2.50)--(24.50,-1.50);
\draw[line width=1.4pt] (23.50,-2.50)--(23.50,-1.50);
\draw[line width=1.4pt] (24.50,-3.50)--(24.50,-2.50);
\draw[line width=1.4pt] (23.50,-3.50)--(23.50,-2.50);
\draw[line width=1.4pt] (23.50,-3.50)--(24.50,-3.50);
\node at (23.50,-4.2) {$N'$};
\fill[black!15] (25.50,-0.50) rectangle ++(1,1);
\fill[black!15] (25.50,-1.50) rectangle ++(1,1);
\fill[black!15] (26.50,-1.50) rectangle ++(1,1);
\fill[black!15] (26.50,-2.50) rectangle ++(1,1);
\fill[black!15] (27.50,-2.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (25.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (25.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (26.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (26.50,-2.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (27.50,-2.50) rectangle ++(1,1);
\draw[line width=1.4pt] (26.50,-0.50)--(26.50,0.50);
\draw[line width=1.4pt] (25.50,-0.50)--(25.50,0.50);
\draw[line width=1.4pt] (25.50,0.50)--(26.50,0.50);
\draw[line width=1.4pt] (25.50,-1.50)--(25.50,-0.50);
\draw[line width=1.4pt] (25.50,-1.50)--(26.50,-1.50);
\draw[line width=1.4pt] (27.50,-1.50)--(27.50,-0.50);
\draw[line width=1.4pt] (26.50,-0.50)--(27.50,-0.50);
\draw[line width=1.4pt] (26.50,-2.50)--(26.50,-1.50);
\draw[line width=1.4pt] (26.50,-2.50)--(27.50,-2.50);
\draw[line width=1.4pt] (28.50,-2.50)--(28.50,-1.50);
\draw[line width=1.4pt] (27.50,-1.50)--(28.50,-1.50);
\draw[line width=1.4pt] (27.50,-2.50)--(28.50,-2.50);
\node at (27.00,-4.2) {$W$};
\fill[black!15] (29.50,-0.50) rectangle ++(1,1);
\fill[black!15] (30.50,-0.50) rectangle ++(1,1);
\fill[black!15] (31.50,-0.50) rectangle ++(1,1);
\fill[black!15] (30.50,-1.50) rectangle ++(1,1);
\fill[black!15] (30.50,-2.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (29.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (30.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (31.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (30.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (30.50,-2.50) rectangle ++(1,1);
\draw[line width=1.4pt] (29.50,-0.50)--(29.50,0.50);
\draw[line width=1.4pt] (29.50,0.50)--(30.50,0.50);
\draw[line width=1.4pt] (29.50,-0.50)--(30.50,-0.50);
\draw[line width=1.4pt] (30.50,0.50)--(31.50,0.50);
\draw[line width=1.4pt] (32.50,-0.50)--(32.50,0.50);
\draw[line width=1.4pt] (31.50,0.50)--(32.50,0.50);
\draw[line width=1.4pt] (31.50,-0.50)--(32.50,-0.50);
\draw[line width=1.4pt] (31.50,-1.50)--(31.50,-0.50);
\draw[line width=1.4pt] (30.50,-1.50)--(30.50,-0.50);
\draw[line width=1.4pt] (31.50,-2.50)--(31.50,-1.50);
\draw[line width=1.4pt] (30.50,-2.50)--(30.50,-1.50);
\draw[line width=1.4pt] (30.50,-2.50)--(31.50,-2.50);
\node at (31.00,-4.2) {$T$};
\fill[black!15] (34.50,-0.50) rectangle ++(1,1);
\fill[black!15] (33.50,-1.50) rectangle ++(1,1);
\fill[black!15] (34.50,-1.50) rectangle ++(1,1);
\fill[black!15] (35.50,-1.50) rectangle ++(1,1);
\fill[black!15] (34.50,-2.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (34.50,-0.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (33.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (34.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (35.50,-1.50) rectangle ++(1,1);
\draw[black!50,line width=0.6pt] (34.50,-2.50) rectangle ++(1,1);
\draw[line width=1.4pt] (35.50,-0.50)--(35.50,0.50);
\draw[line width=1.4pt] (34.50,-0.50)--(34.50,0.50);
\draw[line width=1.4pt] (34.50,0.50)--(35.50,0.50);
\draw[line width=1.4pt] (33.50,-1.50)--(33.50,-0.50);
\draw[line width=1.4pt] (33.50,-0.50)--(34.50,-0.50);
\draw[line width=1.4pt] (33.50,-1.50)--(34.50,-1.50);
\draw[line width=1.4pt] (36.50,-1.50)--(36.50,-0.50);
\draw[line width=1.4pt] (35.50,-0.50)--(36.50,-0.50);
\draw[line width=1.4pt] (35.50,-1.50)--(36.50,-1.50);
\draw[line width=1.4pt] (35.50,-2.50)--(35.50,-1.50);
\draw[line width=1.4pt] (34.50,-2.50)--(34.50,-1.50);
\draw[line width=1.4pt] (34.50,-2.50)--(35.50,-2.50);
\node at (35.00,-4.2) {$X$};
\end{tikzpicture}
\caption{The one-sided pentominoes of the seven non-flip pairs, as given to the programs. A prime denotes
the mirror image. On the page, F and F$'$ are the images \texttt{R5.gif} and \texttt{RR5.gif}, L$'$ is
\texttt{LL5.gif}, N and N$'$ are \texttt{S5.gif} and \texttt{SS5.gif}.}
\label{fig:shapes}
\end{figure}

In the non-flip version, $g$ is a translation, a quarter-turn or a half-turn, and $P_2'$ is a direct
copy. Lemmas~\ref{lem:chains}--\ref{lem:nocycle} hold as stated, cases (d) and (e) of
Lemma~\ref{lem:bounds} do not occur, and the certificate is complete when there is no open family.
Reflecting a whole non-flip solution in a line gives a non-flip solution for the mirror-image pair, and
I, X, W and T are symmetric; so I--F$'$, L$'$--X and N$'$--X follow from I--F, L--X and N--X.

\begin{table}[ht]
\centering
\caption{The run of \texttt{certify\_v2.py} without reflections (log \texttt{certify\_open\_v2.log}). For W--T the $128$
candidates are exponent vectors for two quarter-turns about the middle cell of W; they are $32$
distinct maps $x\mapsto g^{k_x}(x)$ and $8$ distinct placements (a cell fixed by $g$ gets four values of
$k_x$). There are no translation candidates and no open families.}
\label{tab:noflip}
\small
\begin{tabular}{lcrrrr}
\toprule
pair & box $|b|_\infty$ & finite order & translations & candidates & chains valid\\
\midrule
I--F & $14$ & $723$ & $120$ & $0$ & $0$\\
L--X & $12$ & $531$ & $88$ & $0$ & $0$\\
X--N & $11$ & $531$ & $88$ & $0$ & $0$\\
W--T & $11$ & $483$ & $80$ & $128$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:noflip} (computer-verified)]
By the reduction above it suffices to treat I--F, L--X, N--X and W--T. The run of Table~\ref{tab:noflip}
leaves no candidate that satisfies the chain conditions, and there is no open family, so by the lemmas
there is no solution with any finite $S$. As cross-checks, the forced closure of
Section~\ref{sec:checks}(a) without reflections ($|b|_\infty\le12$, $|t|_\infty\le16$, $10\,885\,644$
cases for each pair) decides every case and finds no solution for any of the seven pairs, nor for
X--N in the other order (logs \texttt{closure\_*\_noflip\_v2.log}); the reviewer's independent chain search
finds no valid chain configuration for I--F, L--X, X--N and W--T (\texttt{review/v1/rchain\_noflip.log});
and the reviewer's brute force finds no edge-connected $S$ with at most $12$ cells for I--F and W--T and at
most $13$ cells for L--X and N--X (\texttt{review/v1/rbrute\_*\_noflip\_*.log}).
\end{proof}

\begin{remark}\label{rem:NX}
For N--X and N$'$--X the computation is not needed: a non-flip solution is a solution with reflections
allowed, which the Main Theorem excludes. So these two entries are covered by the Lean proof as well.
The remaining five entries (I--F, I--F$'$, L--X, L$'$--X, W--T) rest on the computation only.
\end{remark}

\section{What remains}\label{sec:open}

\begin{itemize}
\item \emph{Formal proof of the non-flip entries.} Five of the seven entries of
  Proposition~\ref{prop:noflip} are proved by computer only. The same Lean construction should apply
  (there are no glide reflections), but it has not been done.
\item \emph{The classification of Proposition~\ref{prop:disc}} is computer-verified, not formalized.
\item \emph{Other pairs.} The page lists unsolved cases for hexomino pairs (``Here are the unsolved cases
  for hexomino pairs.''), and unsolved pairs for pentahexes, heptiamonds, tetraboloes, tetralines and
  pentapents. We have not attacked them. The method needs a bound for every exponent family; on pairs
  that do have solutions, families without a shared orbit occur (Section~\ref{sec:checks}(e)), so for other
  pairs Lemma~\ref{lem:orbit} may not suffice and the program may stop with ``undecided''.
\item \emph{The value $23$.} The minimality of the entries $23$ (U--X in the first table, U--X, V--X, W--X in
  the non-flip table) has not been checked here.
\item \emph{Literature.} We have not checked whether the X--N case was settled after the version of the page
  that we used (private communications to Friedman, other pages or papers).
\end{itemize}

\subsection*{Acknowledgments}
This work was carried out with the AI system Claude (Anthropic), which produced the argument, the
programs, the Lean code and most of the text, together with computer search. The author takes full
responsibility for the content. The problem and the tables are due to Erich Friedman \cite{F}; the
disconnected solution of Section~\ref{sec:plover} and the non-flip question are credited there to Corey
Plover, and many later additions to the page to George Sicherman.

\end{document}